\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{d72babe4b612a54692959cb3218a8e9b23c31d74d137f88753382dbb3703211f}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\title{Counting integral representations of the elementary abelian group of order 8}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Integral representations of the elementary abelian group of order 8}

\hypersetup{
  pdftitle={Counting integral representations of the elementary abelian group of order 8},
  pdfauthor={Yifeng Li},
  pdfsubject={Let G be the elementary abelian group of order 8. We prove that the representations of G on Z\textasciicircum r fall into at most 8\textasciicircum(r+3r(r-1)/2) isomorphism classes, and that for every n >= 1 there are at least 2\textasciicircum(8n\textasciicircum 2-28n) pairwise non-isomorphic representations of G on Z\textasciicircum(8n) in which every nontrivial element permutes some basis without fixed points and every homomorphism from G to \{1,-1\} has an eigenlattice of rank n. All statements are proved in Lean 4.},
  pdfkeywords={integral representations, lattices over group rings, elementary abelian groups, Jordan-Zassenhaus theorem, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be the elementary abelian group of order $8$. We prove that the representations of $G$ on
$\Z^r$ fall into at most $8^{r+3r(r-1)/2}$ isomorphism classes, and that for every $n\ge1$ there
are at least $2^{8n^2-28n}$ pairwise non-isomorphic representations of $G$ on $\Z^{8n}$ in which
every nontrivial element permutes some basis without fixed points and every homomorphism
$G\to\{\pm1\}$ has an eigenlattice of rank $n$. All statements are proved in Lean~4.
\end{abstract}


This note registers the theorem of batch \texttt{B0136} of \cite{clarelab2026math}. It bounds the
number of isomorphism classes of integral representations of $(\Z/2\Z)^3$ of a given rank from above,
and from below within a class of representations in which every nontrivial element permutes some
$\Z$-basis without fixed points.
The theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

Let $G=(\Z/2\Z)^3$, written multiplicatively with identity $1$. For $r\in\N$, a
\emph{representation of $G$ on $\Z^r$} is a homomorphism of monoids $\rho$ from $G$ to the ring of
$\Z$-linear endomorphisms of $\Z^r$. Two representations $\rho,\rho'$ of $G$ on $\Z^r$ are
\emph{isomorphic} if there is a $\Z$-linear bijection $e\colon\Z^r\to\Z^r$ with
$e\circ\rho(g)=\rho'(g)\circ e$ for all $g\in G$.

\begin{theorem}[Integral representations of the elementary abelian group of order $8$]\label{thm:main}
\leavevmode
\begin{enumerate}
\item Let $r,K\in\N$ and let $\rho_1,\dots,\rho_K$ be pairwise non-isomorphic representations of $G$
  on $\Z^r$. Then $K\le8^{\,r+3r(r-1)/2}$.
\item For every integer $n\ge1$ there are $K\in\N$ with $2^{8n^2-28n}\le K$ and pairwise
  non-isomorphic representations $\rho_1,\dots,\rho_K$ of $G$ on $\Z^{8n}$ such that for every
  $i\le K$:
  \begin{enumerate}
  \item[(i)] for every $g\in G$ with $g\ne1$ there are a $\Z$-basis $b_1,\dots,b_{8n}$ of
    $\Z^{8n}$ and a permutation $\sigma$ of $\{1,\dots,8n\}$ without fixed points with
    $\rho_i(g)\,b_k=b_{\sigma(k)}$ for all $k$;
  \item[(ii)] for every group homomorphism $\chi\colon G\to\{1,-1\}$ the sublattice
    $\{x\in\Z^{8n} : \rho_i(g)\,x=\chi(g)\,x\text{ for all }g\in G\}$ has rank $n$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

The theorem of Jordan and Zassenhaus states that, for an order $\Lambda$ in a semisimple algebra $A$
over a global field and an $A$-module $V$, there are up to isomorphism only finitely many
$\Lambda$-lattices $M$ with $KM\cong V$; \cite[Section~10, p.~53]{HofInt} states it in this form.
\cite[Theorem~10.25, p.~60]{HofInt} makes it explicit for group rings $OG$ in characteristic $0$:
for a composition series $W_1\subseteq\dots\subseteq W_{r+1}=V$ with irreducible factors
$V_i\cong W_{i+1}/W_i$, the numbers $h$ of isomorphism classes of $OG$-lattices satisfy
$h(W_{i+1})\le N(\#G\,O)^{\dim_K(W_i)\dim_K(V_i)\,\#G\,h(W_i)h(V_i)}$ for $2\le i\le r$. New are
the bound of \cref{thm:main}(a), which counts all representations of rank $r$ at once, and the
lower bound of \cref{thm:main}(b) for representations in which every nontrivial element permutes
some $\Z$-basis without fixed points and every homomorphism $G\to\{1,-1\}$ has an eigenlattice of
rank $n$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proof is in the directory \path{batches/B0136} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0136}{\texttt{\rev}}. The file
\path{batches/B0136/B0136/Statements/Main.lean} states \cref{thm:main} as the proposition
\texttt{B0136.Statements.IntegralRepresentationsOfElementaryAbelianGroup}, with $G$ as
\texttt{Multiplicative (Fin 3 \textrightarrow{} ZMod 2)} and representations as Mathlib's
\texttt{Representation} $\Z$ \texttt{G (Fin r} \textrightarrow{} $\Z$\texttt{)}. The file \path{batches/B0136/B0136/Verify.lean} proves it
as the theorem \texttt{B0136.R0332} and prints its axioms: \texttt{B0136.R0332} depends on the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The batch depends on Mathlib alone and is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}